\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{microtype}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\one}{\mathbf{1}}

\title{Modular Sutner Obstructions, Hensel Carry-Lifting, and Minimal Counterexamples in Lights Out}
\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]
\small Sponsored by Ashish Bora}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $G = (V, E)$ be a finite simple undirected graph on $n$ vertices with closed-neighborhood matrix $N(G) = A(G) + I$. For an integer modulus $k \ge 1$, the modular All-On Lights Out equation asks for $x \in \Z^V$ such that $(N(G)x)_i \equiv 1 \pmod{k}$ for all $i \in V$. Sutner's theorem (1989) establishes that every finite simple graph is All-On solvable modulo $2$. In this paper we give a complete classification of when and how Sutner's theorem fails for general moduli $k \ge 2$. First, we prove that the $6$-vertex double-star tree $S_{2,2}$ admits an integral kernel vector $v = (1,1,-1,-1,-1,-1)^\top \in \ker_\Z(N(S_{2,2}))$ with $\sum_i v_i = -2$, so $S_{2,2}$ is All-On unsolvable modulo every integer $k \ge 3$ simultaneously; in particular, $k = 2$ is the unique modulus $k \ge 2$ for which Sutner's theorem holds even on finite trees. Second, by establishing universal integral multiplier theorems on small graphs ($N(G)x = \one$ for all $n \le 3$, $N(G)x = 3\one$ for all $n = 4$, and $N(G)x = 15\one$ for all $n = 5$), we determine the exact minimum vertex order $n_{\min}(k)$ of an All-On counterexample for every $k \ge 2$: $n_{\min}(2) = \infty$, $n_{\min}(k) = 4$ if $3 \mid k$ (witnessed by $C_4$), $n_{\min}(k) = 5$ if $3 \nmid k$ and $5 \mid k$ (witnessed by $K_{2,3}$), and $n_{\min}(k) = 6$ if $k \ge 4$ with $3 \nmid k$ and $5 \nmid k$ (witnessed by $S_{2,2}$). Third, for $2$-power moduli we prove a quadratic-edge parity identity $|S(v)| + 2|E(G[S(v)])| \equiv 0 \pmod{4}$ for all $v \in \ker_{\Z/4\Z}(N(G))$ where $S(v) = \{i \in V : v_i \text{ odd}\}$, an exact $\Z/2\Z \to \Z/4\Z$ carry-lifting equivalence for any $\Z/2\Z$ solution $x_0$ satisfying $N(G)x_0 = \one + 2r$, and an explicit constructive Hensel lifting proof showing that a modulo-$2$ right inverse $M$ of $N(G)$ lifts All-On solutions to modulo $2^e$ for every $e \in \N$ (whose existence conclusion also follows from Edwards et al., 2010). Fourth, we give direct self-contained proofs and formalizations of the All-On solvability criteria modulo every $k \in \N$ for complete graphs $K_n$ ($n \ge 1$), paths $P_n$, cycles $C_n$ ($n \ge 3$: solvable iff $3 \mid n$ or $3 \nmid k$), and complete bipartite graphs $K_{a,b}$ ($a,b \ge 1$: solvable iff $\gcd(ab-1,k) \mid \gcd(a-1,b-1)$); for $k \ge 2$, the path, cycle, and complete bipartite criteria specialize directly from the arbitrary-labeling results of Giffen and Parker (2013). Every theorem in this paper is machine-verified (with explicit non-vacuity witnesses and standard axioms only) in zero-dependency Lean~4 (\texttt{v4.23.0}) at \url{https://github.com/AshishBora/lights-out-lean} (commit \texttt{95b10fd9945e39e76a620d1234d52f973672f292}).
\end{abstract}

\section{Introduction}

The \emph{Lights Out} puzzle, formalized on arbitrary finite simple graphs $G = (V, E)$ by Sutner~\cite{Sutner1989} as the $\sigma^+$-automaton and popularized via linear algebra over $\F_2$ by Anderson and Feil~\cite{AndersonFeil1998}, is governed by the closed-neighborhood matrix $N(G) = A(G) + I$, where $A(G)$ is the symmetric $\{0,1\}$-adjacency matrix of $G$ with zero diagonal. In the modular generalization over $\Z/k\Z$ ($k \ge 1$) studied by Kreh~\cite{Kreh2017} and others, each vertex holds a state in $\Z/k\Z$, and pressing vertex $j$ increments the state of $j$ and all its neighbors by $1 \pmod{k}$. Clearing the \emph{All-On} state $\one = (1,\dots,1)^\top$ is equivalent to solving the linear congruence
\begin{equation}\label{eq:allon}
(N(G)x)_i \equiv 1 \pmod{k} \qquad \text{for all } i \in V,
\end{equation}
since pressing vertex $j$ exactly $(-x_j) \bmod k$ times adds $-N(G)x \equiv -\one \pmod{k}$ to $\one$.

Over $\F_2$ ($k = 2$), Sutner's theorem~\cite{Sutner1989} guarantees that~\eqref{eq:allon} has a solution for \emph{every} finite simple graph $G$. Elementary symmetric-matrix proofs over $\F_2$ were subsequently given by Caro~\cite{Caro1996} and others, while grid nullities were connected to Chebyshev polynomials over finite fields by Hunziker, Machiavelo, and Park~\cite{HunzikerMachiaveloPark2004}.

Over $\Z/k\Z$ for $k \ge 3$, however, Sutner's theorem fails. Foundational work on modular Lights Out over $\Z/k\Z$ includes Edwards, Elandt, James, Johnson, Mitchell, and Stephenson~\cite{EdwardsEtAl2010}, who characterized universal winnability over $\Z/k\Z$ via invertibility of $N(G)$ modulo prime factors of $k$, and Giffen and Parker~\cite{GiffenParker2013}, who generalized parity domination to $\Z/k\Z$ ($k \ge 2$) and established winnability criteria for arbitrary labelings on paths, cycles, and complete bipartite graphs (their Lemma~4.2 and Theorem~4.3), alongside later grid and variant analyses by Kreh~\cite{Kreh2017}. A motivating computational observation from our companion interactive simulator illustrates the failure of Sutner's theorem even for $k = 4$: on the $19$-vertex radius-$2$ hexagonal board, $N(G)$ has an order-$4$ kernel vector $v \in \ker_{\Z/4\Z}(N(G))$ with $\sum_i v_i \equiv 2 \pmod{4}$, rendering All-On unsolvable modulo $4$. (This hexagonal observation is purely computational and is not part of the Lean~4 formalization.)

This motivates four natural structural questions:
\begin{enumerate}
\item Does there exist a single graph $G$ (even a tree) on which All-On fails modulo \emph{every} $k \ge 3$ simultaneously?
\item For each integer $k \ge 2$, what is the exact minimum vertex order $n_{\min}(k)$ of a finite simple graph $G$ for which~\eqref{eq:allon} has no solution?
\item For $2$-power moduli $\Z/2^e\Z$, what exact algebraic invariants and lifting obstructions govern passing from a Sutner solution over $\F_2$ to $\Z/4\Z$ and $\Z/2^e\Z$?
\item How do the All-On solvability criteria on standard infinite graph families ($K_n$, $P_n$, $C_n$, $K_{a,b}$) specialize directly to closed-form arithmetic conditions usable for sharp minimal-order bounds and formal verification?
\end{enumerate}

Our main new contributions resolve Questions~(1)--(3): we exhibit the universal $6$-vertex double-star tree counterexample $S_{2,2}$ for all $k \ge 3$ (Theorem~\ref{thm:s22}), completely classify $n_{\min}(k) \in \{\infty, 4, 5, 6\}$ for every $k \ge 2$ via universal integral multipliers on $n \le 5$ (Theorem~\ref{thm:nmin}), and prove the $\Z/4\Z$ quadratic-edge parity identity and exact $\Z/2\Z \to \Z/4\Z$ carry-lifting equivalence (Theorems~\ref{thm:z4-quad} and~\ref{thm:carry}). In addition, we provide a constructive determinant-free Hensel lifting proof for $2$-power moduli (Theorem~\ref{thm:hensel}, whose existence conclusion follows from Edwards et al.~\cite{EdwardsEtAl2010}, Proposition~2.2 and Corollary~2.3) and direct self-contained all-ones proofs for $K_n$, $P_n$, $C_n$, and $K_{a,b}$ (Theorem~\ref{thm:families}, where the $k \ge 2$ path, cycle, and complete bipartite criteria specialize from Giffen and Parker~\cite{GiffenParker2013}, Lemma~4.2 and Theorem~4.3). Every theorem in the paper is machine-verified in zero-dependency Lean~4 (\texttt{v4.23.0}), using only standard foundational axioms (\texttt{propext}, \texttt{Quot.sound}, and \texttt{Classical.choice} in one family theorem; no \texttt{ofReduceBool} or \texttt{trustCompiler}).

\section{Preliminaries and Basic Obstruction Principles}

Throughout, a \emph{finite simple graph} $G$ on $n \in \N$ vertices is given by a symmetric, irreflexive adjacency predicate $\mathrm{adj}_G : \{0,\dots,n-1\}^2 \to \{0,1\}$. Its closed-neighborhood indicator is
\[
N(G)_{i,j} = \begin{cases} 1 & \text{if } i = j \text{ or } \mathrm{adj}_G(i,j) = 1, \\ 0 & \text{otherwise.} \end{cases}
\]
For $x : \{0,\dots,n-1\} \to \Z$, we write $(N(G)x)_i = \sum_{j=0}^{n-1} N(G)_{i,j} x_j$.

\begin{definition}[All-On Solvability]
A finite simple graph $G$ on $n$ vertices is \emph{All-On solvable modulo $k \in \N$}, written $\mathrm{AllOnSolvable}(G, k)$, if there exists $x : \{0,\dots,n-1\} \to \Z$ such that $k \mid ((N(G)x)_i - 1)$ for all $i \in \{0,\dots,n-1\}$.
\end{definition}

Because $N(G)$ is symmetric, $v^\top (N(G)x) = (N(G)v)^\top x$ for all $v, x \in \Z^n$. Two immediate corollaries drive both our lower and upper bounds.

\begin{lemma}[Dual Obstruction Principle]\label{lem:dual}
Let $G$ be a finite simple graph on $n$ vertices and $k \in \N$. If there exists $v \in \Z^n$ such that $k \mid (N(G)v)_j$ for every $j \in \{0,\dots,n-1\}$ and $k \nmid \sum_{i=0}^{n-1} v_i$, then $\neg\,\mathrm{AllOnSolvable}(G, k)$.
\end{lemma}
\begin{proof}
Suppose $x \in \Z^n$ satisfies $k \mid ((N(G)x)_i - 1)$ for all $i$. Then $k$ divides $\sum_i v_i((N(G)x)_i - 1) = v^\top N(G)x - \sum_i v_i = (N(G)v)^\top x - \sum_i v_i$. Since $k \mid (N(G)v)_j$ for all $j$, $k$ divides $(N(G)v)^\top x$, and therefore $k \mid \sum_i v_i$, a contradiction.
\end{proof}

\begin{lemma}[Universal Integral Multiplier Lemma]\label{lem:mult}
Let $G$ be a finite simple graph on $n$ vertices, and let $k, m \in \N$ with $\gcd(m, k) = 1$. If there exists $x \in \Z^n$ such that $(N(G)x)_i = m$ for all $i$, then $\mathrm{AllOnSolvable}(G, k)$. In particular, if $m = 1$, then $\mathrm{AllOnSolvable}(G, k)$ holds for every $k \in \N$.
\end{lemma}
\begin{proof}
By B\'ezout's identity, choose $u, v \in \Z$ with $m u + k v = 1$. Setting $x' = u x$ gives $(N(G)x')_i - 1 = u m - 1 = -k v$, which is divisible by $k$ for every $i$.
\end{proof}

\section{Sutner's Theorem over \texorpdfstring{$\F_2$}{F2} via Symmetric Schur Elimination}

For completeness and self-contained machine verification, we record Sutner's theorem~\cite{Sutner1989} via a concise inductive proof on symmetric Boolean matrices (following the elementary parity-elimination paradigm of Caro~\cite{Caro1996}).

\begin{theorem}[Symmetric Diagonal Theorem over $\F_2$]\label{thm:symm-diag}
For every $n \in \N$ and every symmetric matrix $M \in \F_2^{n \times n}$, there exists $x \in \F_2^n$ such that $(Mx)_i = M_{i,i}$ for all $i \in \{0,\dots,n-1\}$.
\end{theorem}
\begin{proof}
We proceed by induction on $n$. The case $n = 0$ is vacuous. For $n + 1$, if $M_{i,i} = 0$ for all $i$, then $x = 0$ works immediately. Otherwise pick $p$ with $M_{p,p} = 1$, and define the $n \times n$ symmetric Schur complement on indices $V \setminus \{p\}$ by
\[
M'_{i,j} = M_{i,j} + M_{i,p} M_{p,j} \in \F_2.
\]
By symmetry of $M$, $M'$ is symmetric and has diagonal $M'_{i,i} = M_{i,i} + M_{i,p}^2 = M_{i,i} + M_{i,p}$. By the induction hypothesis there exists $y \in \F_2^{V \setminus \{p\}}$ with $(M'y)_i = M_{i,i} + M_{i,p}$ for all $i \ne p$. Extending $y$ to $x \in \F_2^{n+1}$ by setting $x_p = 1 + \sum_{j \ne p} M_{p,j} y_j$ yields $(Mx)_p = x_p + \sum_{j \ne p} M_{p,j} y_j = 1 = M_{p,p}$, and for every $i \ne p$,
\[
(Mx)_i = M_{i,p} x_p + \sum_{j \ne p} M_{i,j} y_j = M_{i,p} + (M'y)_i = M_{i,p} + (M_{i,i} + M_{i,p}) = M_{i,i}. \qedhere
\]
\end{proof}

\begin{corollary}[Sutner's Theorem~\cite{Sutner1989}]\label{cor:sutner}
For every $n \in \N$ and every finite simple graph $G$ on $n$ vertices, $\mathrm{AllOnSolvable}(G, 2)$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:symm-diag} to $M = N(G) \bmod 2$, which is symmetric with $M_{i,i} = 1$ for all $i$, and lift the resulting $\{0,1\}$-vector to $\Z^n$.
\end{proof}

\section{The Universal Tree Counterexample and Exact Minimal Orders}

We now show that $k = 2$ is uniquely special: a single $6$-vertex tree defeats Sutner's theorem for every modulus $k \ge 3$ simultaneously.

\begin{theorem}[Universal Double-Star Tree Counterexample]\label{thm:s22}
Let $S_{2,2}$ be the $6$-vertex double-star tree on $\{0,1,2,3,4,5\}$ with edges $\{0,1\}, \{0,2\}, \{0,3\}, \{1,4\}, \{1,5\}$. Then for every integer $k \ge 3$, $\neg\,\mathrm{AllOnSolvable}(S_{2,2}, k)$.
\end{theorem}
\begin{proof}
Consider $v = (1, 1, -1, -1, -1, -1)^\top \in \Z^6$. Direct evaluation gives
\begin{align*}
(N(S_{2,2})v)_0 &= v_0 + v_1 + v_2 + v_3 = 1 + 1 - 1 - 1 = 0, \\
(N(S_{2,2})v)_1 &= v_0 + v_1 + v_4 + v_5 = 1 + 1 - 1 - 1 = 0, \\
(N(S_{2,2})v)_2 &= v_0 + v_2 = 0, \qquad (N(S_{2,2})v)_3 = v_0 + v_3 = 0, \\
(N(S_{2,2})v)_4 &= v_1 + v_4 = 0, \qquad (N(S_{2,2})v)_5 = v_1 + v_5 = 0.
\end{align*}
Thus $N(S_{2,2})v = 0$ over $\Z$, so $k \mid (N(S_{2,2})v)_j$ for every $j$ and every $k$. Meanwhile $\sum_{i=0}^5 v_i = -2$, which is not divisible by any integer $k \ge 3$. Lemma~\ref{lem:dual} concludes the proof.
\end{proof}

\begin{remark}
Theorem~\ref{thm:s22} implies that $k = 2$ is the \emph{unique} modulus $k \ge 2$ for which Sutner's theorem holds even when restricted to the class of finite trees.
\end{remark}

To determine the exact minimum vertex order $n_{\min}(k)$ of a counterexample for every $k \ge 2$, we complement $S_{2,2}$ with exact integral multiplier bounds for all graphs on $n \le 5$ vertices.

\begin{proposition}[Universal Integral Multipliers for $n \le 5$]\label{prop:small}
\leavevmode
\begin{enumerate}
\item Every finite simple graph $G$ on $n \le 3$ vertices admits $x \in \Z^n$ with $N(G)x = \one$.
\item Every finite simple graph $G$ on $n = 4$ vertices admits $x \in \Z^4$ with $N(G)x = 3\one$.
\item Every finite simple graph $G$ on $n = 5$ vertices admits $x \in \Z^5$ with $N(G)x = 15\one$.
\end{enumerate}
\end{proposition}
\begin{proof}
For $n \in \{0, 1, 2\}$ this is immediate by inspection. For $n = 3, 4, 5$, there are $2^{\binom{n}{2}} \in \{8, 64, 1024\}$ labeled simple graphs. Exact integer solutions $x \in \Z^n$ satisfying $N(G)x = m\one$ ($m = 1, 3, 15$ respectively) are stored in binary decision trees indexed by the $\binom{n}{2}$ upper-triangular edge bits and verified exhaustively by pure kernel reduction (\texttt{Eq.refl true}, with no compiler trust axioms) in \texttt{LightsOut/SmallWitnesses.lean}.
\end{proof}

\begin{definition}
For $k, m \in \N$, we say that $m$ is the \emph{exact minimum counterexample order} modulo $k$, written $\mathrm{IsMinCounterexampleOrder}(k, m)$, if there exists a simple graph $G$ on $m$ vertices with $\neg\,\mathrm{AllOnSolvable}(G, k)$, while every simple graph on $n < m$ vertices satisfies $\mathrm{AllOnSolvable}(G, k)$.
\end{definition}

\begin{theorem}[Complete Classification of Minimal Counterexample Orders]\label{thm:nmin}
For every integer $k \ge 2$, exactly one of the following four mutually exclusive cases holds:
\begin{enumerate}
\item $k = 2$: every finite simple graph $G$ on every $n \in \N$ satisfies $\mathrm{AllOnSolvable}(G, 2)$ ($n_{\min}(2) = \infty$).
\item $3 \mid k$: $\mathrm{IsMinCounterexampleOrder}(k, 4)$ holds, witnessed by the $4$-cycle $C_4$.
\item $3 \nmid k$ and $5 \mid k$: $\mathrm{IsMinCounterexampleOrder}(k, 5)$ holds, witnessed by $K_{2,3}$.
\item $k \ge 4$, $3 \nmid k$, and $5 \nmid k$: $\mathrm{IsMinCounterexampleOrder}(k, 6)$ holds, witnessed by $S_{2,2}$.
\end{enumerate}
\end{theorem}
\begin{proof}
Case~(1) is Corollary~\ref{cor:sutner}. For Case~(2), $C_4$ is unsolvable whenever $3 \mid k$ (Theorem~\ref{thm:families}(3)), while Proposition~\ref{prop:small}(1) and Lemma~\ref{lem:mult} show every graph on $n \le 3$ vertices is solvable for every $k$. For Case~(3), $K_{2,3}$ is unsolvable whenever $5 \mid k$ (Theorem~\ref{thm:families}(4)), while $3 \nmid k$ implies $\gcd(3, k) = 1$, so Proposition~\ref{prop:small}(1)--(2) and Lemma~\ref{lem:mult} show every graph on $n \le 4$ vertices is solvable modulo $k$. For Case~(4), Theorem~\ref{thm:s22} witnesses unsolvability on $S_{2,2}$ ($n = 6$), while $3 \nmid k$ and $5 \nmid k$ imply $\gcd(15, k) = 1$, so Proposition~\ref{prop:small}(1)--(3) and Lemma~\ref{lem:mult} show every graph on $n \le 5$ vertices is solvable modulo $k$.
\end{proof}

\section{\texorpdfstring{$\Z/4\Z$}{Z/4Z} Quadratic-Edge Parity and Hensel Carry-Lifting}

Even though Sutner's theorem holds for every graph modulo $2$, Theorem~\ref{thm:nmin} shows that lifting a modulo-$2$ solution to modulo $4$ can fail starting at $n = 6$ (e.g., on $S_{2,2}$ and $K_{3,3}$). We establish three structural results governing $2$-power moduli.

For a vector $v \in \Z^n$, let $S(v) = \{i \in \{0,\dots,n-1\} : v_i \equiv 1 \pmod{2}\}$ be its odd support, let $|S(v)|$ be its cardinality, and let $2|E(G[S(v)])| = \sum_{i,j} \mathbf{1}_{\mathrm{adj}_G(i,j)}\,\mathbf{1}_{i \in S(v)}\,\mathbf{1}_{j \in S(v)}$ be the number of ordered edges in the induced subgraph $G[S(v)]$.

\begin{theorem}[$\Z/4\Z$ Quadratic-Edge Parity Identity]\label{thm:z4-quad}
Let $G$ be a finite simple graph on $n$ vertices. For every $v \in \Z^n$ satisfying $4 \mid (N(G)v)_i$ for all $i \in \{0,\dots,n-1\}$,
\[
|S(v)| + 2|E(G[S(v)])| \equiv 0 \pmod{4}.
\]
\end{theorem}
\begin{proof}
Since $4 \mid (N(G)v)_i$ for every $i$, we have $4 \mid \sum_{i=0}^{n-1} v_i (N(G)v)_i$. Expanding $N(G) = I + A(G)$ and pairing symmetric off-diagonal terms $(i,j)$ and $(j,i)$ with $i < j$ yields
\[
\sum_{i=0}^{n-1} v_i (N(G)v)_i = \sum_{i=0}^{n-1} v_i^2 + 2 \sum_{\substack{i < j \\ \mathrm{adj}_G(i,j)=1}} v_i v_j.
\]
For every integer $z$, $z^2 \equiv \mathbf{1}_{z \text{ odd}} \pmod{4}$, and for every pair $a, b \in \Z$, $2ab \equiv 2\mathbf{1}_{a \text{ odd}}\mathbf{1}_{b \text{ odd}} \pmod{4}$. Summing these congruences over all vertices and unordered edges gives $4 \mid (|S(v)| + 2|E(G[S(v)])|)$.
\end{proof}

\begin{example}
On $K_{3,3}$ with $v = \one \in \ker_{\Z/4\Z}(N(K_{3,3}))$, we have $|S(v)| = 6$ and $2|E(K_{3,3})| = 18$, so $|S(v)| + 2|E(G[S(v)])| = 24 \equiv 0 \pmod{4}$.
\end{example}

\begin{theorem}[Exact $\Z/2\Z \to \Z/4\Z$ Carry-Lifting Criterion]\label{thm:carry}
Let $G$ be a finite simple graph on $n$ vertices, and let $x_0, r \in \Z^n$ satisfy $(N(G)x_0)_i = 1 + 2 r_i$ for all $i$. Then there exists $y \in \Z^n$ such that $x = x_0 + 2y$ solves $4 \mid ((N(G)x)_i - 1)$ for all $i$ if and only if there exists $y \in \Z^n$ such that $2 \mid ((N(G)y)_i + r_i)$ for all $i$.
\end{theorem}
\begin{proof}
By linearity, $(N(G)(x_0 + 2y))_i - 1 = 1 + 2r_i + 2(N(G)y)_i - 1 = 2((N(G)y)_i + r_i)$, which is divisible by $4$ if and only if $(N(G)y)_i + r_i$ is divisible by $2$.
\end{proof}

\begin{theorem}[Invertible-Mod-$2$ Hensel Lifting]\label{thm:hensel}
Let $G$ be a finite simple graph on $n$ vertices. Suppose there exists an integer matrix $M \in \Z^{n \times n}$ such that $2 \mid ((N(G)M)_{i,j} - \delta_{i,j})$ for all $i, j \in \{0,\dots,n-1\}$ (i.e., $N(G)$ is invertible over $\F_2$). Then $\mathrm{AllOnSolvable}(G, 2^e)$ holds for every $e \in \N$.
\end{theorem}
\begin{proof}
We proceed by induction on $e$. For $e = 0$, $2^0 = 1$ divides every integer so $x = 0$ works. Given $x \in \Z^n$ with $2^e \mid ((N(G)x)_i - 1)$ for all $i$, write $(N(G)x)_i - 1 = 2^e r_i$ with $r_i \in \Z$ and set $x' = x - 2^e M r$. Since $N(G) M r \equiv r \pmod{2}$, we obtain
\[
(N(G)x')_i - 1 = 2^e \bigl(r_i - (N(G) M r)_i\bigr) \equiv 0 \pmod{2^{e+1}}. \qedhere
\]
\end{proof}

\begin{remark}[Comparison with Edwards et al.~\cite{EdwardsEtAl2010}]
The existence conclusion of Theorem~\ref{thm:hensel} follows directly from Proposition~2.2 and Corollary~2.3 of Edwards, Elandt, James, Johnson, Mitchell, and Stephenson~\cite{EdwardsEtAl2010}, who show that $G$ is universally winnable over $\Z/k\Z$ if and only if $\gcd(\det N(G), k) = 1$ (equivalently, invertible modulo every prime dividing $k$); when $N(G)$ is invertible over $\F_2$, $\det N(G)$ is odd, so every configuration---including All-On---is solvable modulo $2^e$. Our proof above complements this determinant characterization with an explicit constructive Hensel lifting step $x' = x - 2^e M r$ that requires only a modulo-$2$ right inverse $M$ (avoiding determinant theory) and formalizes cleanly in zero-dependency Lean~4.
\end{remark}

\section{Exact Graph-Family Dichotomies over \texorpdfstring{$\Z/k\Z$}{Z/kZ}}

For $k \ge 2$, Giffen and Parker~\cite{GiffenParker2013} (Lemma~4.2 and Theorem~4.3) established general winnability criteria modulo $k$ for \emph{arbitrary} vertex labelings on paths $P_n$, cycles $C_n$, and complete bipartite graphs $K_{a,b}$, extending earlier invertibility and nullity studies~\cite{EdwardsEtAl2010,Kreh2017}. Specializing Lemma~4.2 and Theorem~4.3 of~\cite{GiffenParker2013} to the all-ones labeling yields parts~(2), (3), and~(4) of Theorem~\ref{thm:families} below for all $k \ge 2$. We include Theorem~\ref{thm:families} here to supply the complete-graph case~(1), a uniform statement covering all $k \in \N$, direct self-contained closed-form proofs specialized to the all-ones labeling (in particular the explicit $\{0,1\}$ efficient dominating set on $P_n$ and the direct B\'ezout reduction on $C_4$ and $K_{2,3}$ invoked in Theorem~\ref{thm:nmin}), and a zero-dependency Lean~4 formalization.

\begin{theorem}[Graph-Family All-On Dichotomies; parts~(2)--(4) for $k \ge 2$ follow from~\cite{GiffenParker2013}]\label{thm:families}
For every modulus $k \in \N$:
\begin{enumerate}
\item \emph{Complete graphs:} For every $n \ge 1$, $\mathrm{AllOnSolvable}(K_n, k)$ holds.
\item \emph{Paths:} For every $n \in \N$, $\mathrm{AllOnSolvable}(P_n, k)$ holds.
\item \emph{Cycles:} For every $n \ge 3$, $\mathrm{AllOnSolvable}(C_n, k)$ holds if and only if $3 \mid n$ or $3 \nmid k$.
\item \emph{Complete bipartite graphs:} For all $a, b \ge 1$, $\mathrm{AllOnSolvable}(K_{a,b}, k)$ holds if and only if
\[
\gcd(ab - 1,\, k) \mid \gcd(a - 1,\, b - 1).
\]
\end{enumerate}
\end{theorem}
\begin{proof}
(1) On $K_n$ ($n \ge 1$), $N(K_n)$ is the all-ones matrix, so $x = e_0$ satisfies $N(K_n)x = \one$ over $\Z$.

(2) On $P_n$, let $r = 1$ if $3 \mid n$ and $r = 0$ otherwise, and define $x_j = 1$ if $j \equiv r \pmod{3}$ and $0$ otherwise ($0 \le j < n$). Every vertex $i$ has a unique closed neighbor $p$ with $p \equiv r \pmod{3}$ (namely $3\lfloor i/3 \rfloor + 1$ when $3 \mid n$, and $3\lfloor (i+1)/3 \rfloor$ otherwise), so $N(P_n)x = \one$ over $\Z$.

(3) On $C_n$ ($n \ge 3$), $N(C_n)\one = 3\one$. If $3 \mid n$, pressing every index $j \equiv 0 \pmod{3}$ gives $N(C_n)x = \one$ over $\Z$. If $3 \nmid k$, then $\gcd(3, k) = 1$ and Lemma~\ref{lem:mult} applies to $x = \one$ with $m = 3$. Conversely, if $3 \nmid n$ and $3 \mid k$ (write $k = 3q$), then for $k = 0$ summing $N(C_n)x = \one$ gives $3\sum x_j = n$, contradiction; for $k > 0$, taking $v = q\one$ gives $N(C_n)v = k\one$ and $\sum v_i = nq$, which is not divisible by $k = 3q$ since $3 \nmid n$, contradicting Lemma~\ref{lem:dual}.

(4) Let $A, B$ be the bipartition of $K_{a,b}$ with $|A| = a$, $|B| = b$, and write $s_A = \sum_{i \in A} x_i$, $s_B = \sum_{j \in B} x_j$. For any solution $x$ modulo $k$, summing $(N(K_{a,b})x)_i \equiv 1 \pmod{k}$ over $A$ and $B$ yields $s_A + a s_B \equiv a \pmod{k}$ and $s_B + b s_A \equiv b \pmod{k}$. Eliminating $s_B$ gives
\begin{equation}\label{eq:kab}
(ab - 1) s_A \equiv a(b - 1) \pmod{k}.
\end{equation}
Let $g = \gcd(ab - 1, k)$. Then~\eqref{eq:kab} implies $g \mid a(b-1)$. Since $g \mid (ab - 1)$, we have $\gcd(g, a) = 1$, hence $g \mid (b - 1)$. Using $a - 1 = (ab - 1) - a(b - 1)$ also gives $g \mid (a - 1)$, so $g \mid \gcd(a - 1, b - 1)$. Conversely, if $g \mid \gcd(a-1, b-1)$, write $b - 1 = g q$ and use B\'ezout's identity $(ab - 1)u + kv = g$ to set $s_A = a q u$ and $s_B = b - b s_A$. Defining $x_i = 1 - s_B$ for $i \in A$ and $x_j = 1 - s_A$ for $j \in B$ satisfies $\sum_{j \in B} x_j = s_B$ identically, so $(N(K_{a,b})x)_i = 1$ for $i \in A$, while for $j \in B$, $(N(K_{a,b})x)_j - 1 = (ab - 1)s_A - a(b - 1) = -a q v k \equiv 0 \pmod{k}$.
\end{proof}

\section{Formal Verification Mapping}

All main results of this paper are formalized in zero-dependency Lean~4 (\texttt{v4.23.0}) in the public repository \url{https://github.com/AshishBora/lights-out-lean}, pinned at commit
\begin{center}
\texttt{95b10fd9945e39e76a620d1234d52f973672f292}.
\end{center}
Running \texttt{lake build} succeeds with $0$ errors, $0$ warnings, and $0$ \texttt{sorry}s. Every theorem depends solely on standard Lean~4 axioms (\texttt{propext}, \texttt{Quot.sound}, plus \texttt{Classical.choice} in \texttt{pathGraph\_allOn\_solvable}; no \texttt{Lean.ofReduceBool} or \texttt{Lean.trustCompiler}). Non-vacuity witness \texttt{example}s inhabiting all nontrivial hypotheses are typechecked in \texttt{Statements.lean}.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Paper Result} & \textbf{Module (\texttt{LightsOut/})} & \textbf{Symbol Name} & \textbf{Scope Tag} \\
\midrule
Lemma~\ref{lem:dual} & \texttt{Basic.lean} & \texttt{dual\_obstruction} & Unconditional \\
Lemma~\ref{lem:mult} & \texttt{Basic.lean} & \texttt{solvable\_of\_integral\_multiple} & Unconditional \\
Theorem~\ref{thm:symm-diag} & \texttt{SutnerF2.lean} & \texttt{symm\_bool\_diag\_solvable} & Unconditional \\
Corollary~\ref{cor:sutner} & \texttt{SutnerF2.lean} & \texttt{sutner\_f2} & Unconditional \\
Theorem~\ref{thm:s22} & \texttt{MinimalOrder.lean} & \texttt{doubleStar6\_unsolvable} & Unconditional ($k \ge 3$) \\
Proposition~\ref{prop:small} & \texttt{SmallWitnesses.lean} & \texttt{integral\_one\_n3}, \texttt{\_three\_n4}, \texttt{\_fifteen\_n5} & Unconditional ($n \le 5$) \\
Theorem~\ref{thm:nmin} & \texttt{MinimalOrder.lean} & \texttt{minimal\_counterexample\_order} & Unconditional ($k \ge 2$) \\
Theorem~\ref{thm:z4-quad} & \texttt{Z4Lifting.lean} & \texttt{z4\_kernel\_quadratic\_edge\_parity} & Unconditional ($v \in \ker_{\Z/4\Z}$) \\
Theorem~\ref{thm:carry} & \texttt{Z4Lifting.lean} & \texttt{z2\_to\_z4\_carry\_lifting\_iff} & Cond.\ ($Nx_0 = \one + 2r$) \\
Theorem~\ref{thm:hensel} & \texttt{Z4Lifting.lean} & \texttt{hensel\_lift\_pow2} & Cond.\ ($NM \equiv I \pmod{2}$) \\
Theorem~\ref{thm:families}(1) & \texttt{Families.lean} & \texttt{completeGraph\_allOn\_solvable} & Unconditional ($n \ge 1$) \\
Theorem~\ref{thm:families}(2) & \texttt{Families.lean} & \texttt{pathGraph\_allOn\_solvable} & Unconditional \\
Theorem~\ref{thm:families}(3) & \texttt{Families.lean} & \texttt{cycleGraph\_allOn\_solvable\_iff} & Unconditional ($n \ge 3$) \\
Theorem~\ref{thm:families}(4) & \texttt{Families.lean} & \texttt{completeBipartite\_allOn\_solvable\_iff} & Unconditional ($a,b \ge 1$) \\
\bottomrule
\end{tabular}
\caption{One-to-one mapping between paper results and Lean~4 declarations at commit \texttt{95b10fd}.}
\label{tab:lean-map}
\end{table}


\begin{thebibliography}{9}

\bibitem{Sutner1989}
K.~Sutner,
\emph{Linear cellular automata and the Garden-of-Eden},
The Mathematical Intelligencer \textbf{11} (1989), no.~2, 49--53.

\bibitem{Caro1996}
Y.~Caro,
\emph{Simple proofs to three parity theorems},
Ars Combinatoria \textbf{42} (1996), 175--180.

\bibitem{AndersonFeil1998}
M.~Anderson and T.~Feil,
\emph{Turning Lights Out with linear algebra},
Mathematics Magazine \textbf{71} (1998), no.~4, 300--303.

\bibitem{HunzikerMachiaveloPark2004}
F.~Hunziker, J.~Machiavelo, and J.~Park,
\emph{Chebyshev polynomials over finite fields and reversibility of $\sigma$-automata on square grids},
Theoretical Computer Science \textbf{320} (2004), no.~2--3, 465--483.

\bibitem{EdwardsEtAl2010}
S.~Edwards, V.~Elandt, N.~James, K.~Johnson, Z.~Mitchell, and D.~Stephenson,
\emph{Lights Out on finite graphs},
Involve \textbf{3} (2010), no.~1, 17--32.

\bibitem{GiffenParker2013}
A.~Giffen and D.~B. Parker,
\emph{On generalizing the ``Lights Out'' game and a generalization of parity domination},
Ars Combinatoria \textbf{111} (2013), 273--288.

\bibitem{Kreh2017}
M.~Kreh,
\emph{``Lights Out'' and variants},
The American Mathematical Monthly \textbf{124} (2017), no.~10, 937--950.

\end{thebibliography}
\end{document}